\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.06in,textheight=8.58in,hcentering]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\F}{\mathbb F}
\newcommand{\Aff}{\operatorname{AGL}_1}
\newcommand{\Irr}{\operatorname{Irr}}
\title[Large character degrees and derived length]{A sharp derived-length threshold for\\ a question on large character degrees}
\author{Sunidhi Ashtekar}
\author{Sarvesh Kapre}
\date{December 2026}

\begin{document}
\begin{abstract}
Suppose the largest irreducible complex character degree of a finite
group is the prime-to-$p$ part of its order. Among groups without a
normal abelian Sylow $p$-subgroup, the supremum of the squared degree
divided by the group order is $1/p$ in derived length at most three.
It is one in derived length four, even with Sylow nilpotency class fixed
at $1+j(p-1)$ for any $j\ge1$. Thus for $p=2$ the length-four
counterexamples to Simon's question realize every Sylow nilpotency
class at least two.
\end{abstract}
\maketitle
\section{The question}
Write $b(G)=\max_{\chi\in\Irr(G)}\chi(1)$ and let $|G|_{p'}$ be the
largest divisor of $|G|$ coprime to $p$. Put $R(G)=b(G)^2/|G|$.
Simon \cite{simon} asked if $b(G)=|G|_{2'}$ and $R(G)>1/2$ force a
normal abelian Sylow $2$-subgroup. He proved the implication for
metabelian groups. Robinson observed there that these assumptions
exclude a quotient of order two. Our earlier affine examples
\cite{affine} answer the unrestricted question negatively but use
nonsolvable groups. Here we determine the transition within solvable
groups.

\begin{theorem}\label{main}
Fix a prime $p$. Consider finite groups $G$ with $b(G)=|G|_{p'}$
whose Sylow $p$-subgroups are not both normal and abelian.
\begin{enumerate}
\item If $G'''=1$, then $R(G)\le 1/p$. There are groups of derived
length three with $R(G)$ arbitrarily close to $1/p$ from below.
\item For each $j\ge 1$ there are groups of derived length four with
$R(G)$ arbitrarily close to one, whose Sylow $p$-subgroups are nonnormal
and have nilpotency class $1+j(p-1)$.
\end{enumerate}
\end{theorem}

\section{The bound at length three}
Let $\chi$ be irreducible of degree $d=|G|_{p'}$ with $d^2>|G|/p$.
If $G/G'$ has order divisible by $p$, there is a linear character
$\lambda$ of order $p$. The $p$ twists $\chi\lambda^i$, $0\le i<p$,
are distinct. Indeed equality of two of them implies by taking
determinants that $\lambda^{(i-k)d}=1$, hence $i=k$. This contradicts
the sum of squared degrees. Consequently every Sylow $p$-subgroup
of $G$ lies in $G'$.

Assume $G'''=1$. Then $G''$ is abelian and normal. By It\^o's
divisibility theorem \cite{ito}, $d$ divides $[G:G'']$, so $G''$ is
a $p$-group. The unique Sylow $p$-subgroup of the abelian group $G'/G''$
lifts to a normal $p$-subgroup $P$ of $G$. Since $[G:G']$ is prime to
$p$, this is a Sylow subgroup of $G$.

On restriction to $P$ the irreducible constituents of $\chi$ are
conjugate with equal multiplicities by Clifford theory. Their common
degree divides $d$ and is a power of $p$, hence is one. Thus $P'$
acts trivially. If $P'\ne1$, the quotient $G/P'$ has order at most
$|G|/p$ and an irreducible character of degree $d$, a contradiction.
This proves the bound, without requiring $d$ to be maximal.

\section{A character on a permutational wreath product}
For a power $Q>2$ of $p$ write $A=\Aff(Q)$, acting on $\F_Q$ by
$x\mapsto ax+b$ with $a\ne0$. This group has order $Q(Q-1)$ and
derived subgroup the translations. Indeed the multipliers commute
modulo translations, and a fixed scalar $a\ne1$ yields all translations
by commutation. The action is doubly transitive, so the permutation
module modulo constants is irreducible of degree $Q-1$. Denote it by
$V$. The other irreducibles are the $Q-1$ linear characters from the
multipliers, by the sum of squares.

Let $H$ act on a nonempty set $\Omega$ of size $n$, and form
$G=A^\Omega\rtimes H$ by permuting the factors. The external tensor
product $V^{\otimes\Omega}$ is irreducible for the base and extends to
$G$ by permuting the tensor positions. Tensor this extension with an
inflated irreducible $H$-module $W$ of degree $e$. The result is
irreducible. Indeed its base endomorphism algebra is
$1\otimes\operatorname{End}(W)$, and the endomorphisms commuting also
with $H$ are the scalars. This gives a degree $d$ with
\[
 d=(Q-1)^n e,\qquad
 \frac{d^2}{|G|}=(1-Q^{-1})^n\frac{e^2}{|H|}.
\]
If $e=|H|_{p'}$, then $d=|G|_{p'}$.

For $T\in\operatorname{Syl}_p(H)$ a Sylow subgroup of $G$ is
$P=M\rtimes T$, with $M=(\F_Q,+)^\Omega$. If $T$ moves a point then
$P$ is nonnormal. Modulo $M$, commuting a moving element of $T$ with
a nonidentity scalar supported at that point gives a nonidentity
base element, outside the image of $P$.

\subsection*{Sharpness at length three}
Take $H=C_p$ acting regularly and $e=1$. For $Q-1>p$ the degree
$d=(Q-1)^p$ is maximal. To see this, classify the irreducibles of
the base by their $p$ tensor factors. A nonconstant tuple has orbit
size $p$, so induces irreducibly by the restriction formula and
Frobenius reciprocity. Its induced degree is at most $p(Q-1)^{p-1}$,
since some factor is linear. A constant tuple extends by permutation
of positions. Its $p$ twists by quotient characters are inequivalent
by Schur's lemma and exhaust its induction by dimension. Every
irreducible of $G$ occurs over one of these tuples.

The group has derived length at most three. Its derived subgroup
contains $M$ and an element acting on some coordinate of $M$ by a
nonidentity scalar, obtained by commuting a scalar with a generator
of $H$. Hence the length is exactly three. The ratio
$(1-Q^{-1})^p/p$ tends to $1/p$ from below.

\section{The length-four construction}
Fix $j\ge1$, take $q=p^f>2$ with $f\ge j$ and use $H=\Aff(q)$.
In the additive group $T$ of $\F_q$, choose an $\F_p$-subspace $U$
of codimension $j$. Take as $\Omega$ the orbit of $U$ under affine
maps, as a set of subsets of $\F_q$. Every $T$-orbit consists of
the translates of one scalar multiple of $U$, so has size $p^j$.
In particular $P$ is nonnormal.

Take $W$ to be the degree $q-1$ module for $H$ constructed above.
Then $d=|G|_{p'}$ and
\[
 \frac{d^2}{|G|}=(1-Q^{-1})^{|\Omega|}(1-q^{-1}).
\]
First choose $q$ large, then choose $Q$ large with $q$ fixed.
The ratio can exceed any prescribed number less than one. Whenever
it exceeds $1/2$, no other irreducible degree can be as large.
The group is an extension of two metabelian groups, so has derived
length at most four. The bound already proved rules out length at
most three.

\subsection*{The Sylow class}
Let $I$ be the augmentation ideal of $\F_p[T]$. Since both $M$ and
$T$ are abelian, the lower central series satisfies
$\gamma_{r+1}(P)=I^r M$ for $r\ge1$. Indeed the commutators with
$t\in T$ act by differences $t-1$. On each orbit the action factors
through a regular elementary abelian quotient of rank $j$. Thus the
corresponding summand of $M$ consists of copies of the regular module
of that quotient, one per $\F_p$-basis element of $\F_Q$. Its group
algebra is
\[
 \F_p[X_1,\ldots,X_j]/(X_1^p,\ldots,X_j^p),
\]
where $X_i$ maps to a basis generator minus one. The map is surjective
and both dimensions are $p^j$. The image of $I$ is the ideal generated
by the variables, whose last nonzero power is $j(p-1)$ by the monomial
basis. This proves the asserted class. See also Liebeck \cite{liebeck}
for the class of regular wreath products with abelian factors.

\subsection*{Example}
For $p=2$, $q=4$, $Q=16$ and $j=2$, the orbit consists of four
singletons. The order is $39813120000$, the degree is $151875$, and
$R(G)=151875/262144>1/2$. The Sylow subgroup has class three.
For $j=1$ the same fields give six affine lines, class two and
$R(G)=34171875/67108864>1/2$. The script \texttt{verify.py} checks
the permutation models separately. The proof needs no computation.

\smallskip
\noindent\textit{Contributions and use of AI.}
Both authors contributed to planning, discussion and prompting on the
underlying project. OpenAI Codex developed the derived-length argument,
the examples and verification code, and drafted this manuscript.

\end{document}